\documentclass[aps,prl,10pt,twocolumn,superscriptaddress,longbibliography]{revtex4-2}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,xcolor}
\definecolor{apsblue}{RGB}{24,58,108}
\usepackage[colorlinks=true,linkcolor=apsblue,citecolor=apsblue,urlcolor=apsblue]{hyperref}
\hypersetup{pdftitle={Generalized Entropy Decrease on Cosmological Horizons},pdfauthor={Jiaxu Wen}}
\newcommand{\dd}{\mathrm d}
\newcommand{\PA}{P_{\mathrm A}}
\newcommand{\PB}{P_{\mathrm B}}
\newcommand{\vol}{\epsilon_g}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother
\title{Generalized Entropy Decrease on Cosmological Horizons}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}
\date{Version 1.2.0, 31 December 2026}
\begin{abstract}
Must the growth of a cosmological horizon compensate for the loss of matter entropy on the observer side? We construct two four-dimensional semiclassical solutions in which generalized entropy decreases between strictly ordered complete Cauchy surfaces. In a closed scalar-tensor cosmology, charged layers of finite thickness support two independently measurable signs of a compact three-form electric field. Occupation costs positive energy, yet reversing either sign leaves the stress and all forces on the material unchanged for every regular history. When the observer loses access to one member of each of $N$ entangled pairs, the matter entropy falls by $N\log 2$ while the full gravitational entropy grows by less than $0.344N$ nats. In a second solution the bulk horizon cuts a timelike sheet of massless Dirac fields along a spacelike surface. A change of vacuum correlations then allows a decrease even at fixed total entangling length and fixed number of circles.
\end{abstract}
\maketitle
\setcounter{secnumdepth}{2}

\section{The forward comparison}\label{sec:question}

Suppose a cosmological horizon separates two entangled systems in a pure state. Once both lie beyond the horizon, the pair ceases to contribute to the entropy on the observer side. Does the gravitational cost of the pair, including the energy that keeps it localized, force the horizon entropy to grow by at least as much?

For a future-infinite timelike observer $W$, write $\mathcal P=I^-(W)$ and $\mathcal H=\partial\mathcal P$. On a complete spatial slice $\Sigma$ the generalized entropy is
\begin{equation}
 S_{\rm gen}=S_{\rm grav}(\mathcal H\cap\Sigma)+S_{\rm out}(\mathcal P\cap\Sigma) .\label{eq:generalized}
\end{equation}
Here ``out'' denotes the observer side. Wall's formulation of the generalized second law~\cite{SheetWallLaw,SheetWallCorr} requires $\Delta S_{\rm gen}\ge0$ for every state when the second slice is nowhere earlier than the first [Sec.~2.2, Eqs.~(8)--(10) of Ref.~\cite{SheetWallLaw}]. We take differences later minus earlier. We use the regime of Sec.~5.2, item~2 there: a smooth classical geometry responds to the quantum matter. The scalar polarizations of gravity are classical along with the metric.

Both matter models below violate this forward inequality. For $N$ copies of a compact gauge theory on a closed spatial three-sphere we find, in nats,
\begin{align}
 \Delta S_{\rm out}&=-N\log2,\qquad 0<\Delta S_{\rm grav}<0.344N,\nonumber\\
 \Delta S_{\rm gen}&<(0.344-\log2)N<-0.349N .\label{eq:result}
\end{align}
The inequalities hold for every finite positive integer $N$ with the couplings given below. They compare two smooth spherical cuts of the same cosmological horizon in one pure state. Wall~\cite{WallANEC} uses both time directions on different horizons [\href{https://arxiv.org/abs/0910.5751v2}{Eqs.~(15)--(19)}]. Akers \emph{et al.}~\cite{Akers} organize implications by the first nonzero perturbative order (\href{https://arxiv.org/abs/1610.08968}{Sec.~3}). Here we evaluate the forward difference directly at finite coupling.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{assets/Figure_1.pdf}
\caption{\textbf{Entangled three-form fluxes at zero bias.} (a),(b) Great two-spheres through $W$ at a common comoving scale. The blue cap $\chi<\tau$ contains pair $A$ only on $\Sigma_-$; pair $B$ stays outside. (c) The two branches have $E=\pm P$ and the same excess energy above empty flux (density in units of $\gamma\kappa r^4$). Orange bands mark the belts [Supplement Eq.~(S7)]. Both cuts (vertical dashed lines) have $E=0$.}
\label{fig:belts}
\end{figure*}

One can read the electric sign locally in the first example, while gravity couples to the square of the field. The signs of two separated profiles can thus vary independently with identical sources for the geometry. The second example uses a different property: a bulk null horizon can be spacelike when restricted to the matter. In both cases the geometry fixes which part of the quantum algebra is accessible.

\section{Two signs with positive occupation energy}\label{sec:pair}

\paragraph{Charged volumes.}
A three-form potential in four dimensions has a four-form field strength. In the absence of charge its electric displacement $E$ is a single constant on a connected region. A charged membrane can change that constant~\cite{BP,Bandos}. We spread each change through a material layer, and make its magnitude a momentum of compact fields in the layer. World-volume theories also use top forms to generate a dynamical charge~\cite{Townsend}.

Let $C$ be a polar angle determined by the gravitational scalar fields. The four belts $W_j$ are preimages of
\begin{gather}
 [0.50,0.55],\quad[0.65,0.70],\nonumber\\
 [1.55,1.60],\quad[1.70,1.75] .\label{eq:belts}
\end{gather}
Let $F_j(C)$ rise smoothly from zero to one across $W_j$, with derivative supported in the belt, and let $w_j$ be a positive interior weight of maximum one, extended smoothly by zero. Use two internal three-forms in each belt. A two-form varied freely at each face joins their tangential potentials and transmits opposite momenta $q_j,-q_j$. Gauge transformations at both faces remain free. In each copy Gauss' law gives
\begin{equation}
 \dd E=\sum_jq_j\dd F_j,\qquad E=e+\sum_j q_jF_j .\label{eq:gauss}
\end{equation}
The northern displacement $e$ and four charges $q_j$ are the five integer momenta of the full quantum theory per copy. Appendix~\ref{app:phase} gives the action and conjugate angles. The two internal fields meet at coincident spacetime points on each face.

\paragraph{Information and energy.}
Write $\PA=F_1-F_2$, $\PB=F_3-F_4$, $P=\PA+\PB$. The four states
\begin{equation}
 |x,y\rangle=|e=0;x,-x,y,-y\rangle,\qquad x,y=\pm1\label{eq:signs}
\end{equation}
carry $E=x\PA+y\PB$ [Fig.~\ref{fig:belts}]. A local displacement measurement between the first two belts reads $x$; between the last two it reads $y$. There is also a conjugate shift on each pair and the volume between its belts. Squaring the unit shift and projecting onto opposite signs gives the transition between them (Supplement Sec.~4). Thus the signs belong to two independently accessible quantum systems.

Let $r^2=\sum_{I=1}^{10}(\varphi^I)^2$ for the gravitational scalars. Use $\kappa=1/4$ and a positive $\gamma$ fixed below. At zero bias the full energy density of one matter copy at fixed momenta is
\begin{align}
 V_\ell&=\gamma r^4\left[U+\kappa E_\ell^2+\kappa\sum_jw_j q_{j\ell}^2\right],\nonumber\\
 U&=1-\kappa\left(P^2+\sum_j w_j\right)\ge\tfrac12 .\label{eq:energy}
\end{align}
Here $\ell$ labels copies and $U$ is a neutral contribution that binds the charged profiles. Emptying the first pair on the same substrate lowers the density by
\begin{equation}
 \gamma\kappa r^4(\PA^2+w_1+w_2) .\label{eq:positive}
\end{equation}
Both signs cost the same positive integrated energy. The weights and the northern collar control all five quadratic momentum costs, giving a finite thermal trace on every regular compact slice (Supplement Sec.~3).

\paragraph{Identical backreaction.}
The two profiles have disjoint supports in \emph{material} coordinates. Thus $\PA\PB=0$ even when the layers move. In each state of Eq.~\eqref{eq:signs}, $E^2=P^2$ and $q_j^2=1$ pointwise. For the projector $\Pi$ onto the product of these four-state spaces,
\begin{equation}
 V\Pi=\frac{\lambda r^4}{4}\Pi,\qquad V=\sum_\ell V_\ell,\qquad \gamma=\frac{\lambda}{4N} .\label{eq:source}
\end{equation}
This identity holds before varying the metric or material fields. The stress and each material force act as multiples of the identity on the whole sector. Their connected fluctuations vanish even at unequal times (Appendix~\ref{app:source}). In particular the source for the geometry is the same on every component of the pure state
\begin{equation}
 |\Psi_0\rangle=\bigotimes_{\ell=1}^N
 \frac{|+1,+1\rangle_\ell+|-1,-1\rangle_\ell}{\sqrt{2}} .\label{eq:state}
\end{equation}

In each copy the two plateaux give the same outcome, $+1$ or $-1$ with equal probabilities. A measurement of $E$ in a small ball resolves the sign. The gravitational fields that locate the layers retain no record of it.

\section{A horizon fixed by the coupled solution}\label{sec:horizon}

With $M^2=(8\pi G)^{-1}$, $\mathcal F=M^2-r^2/6$ and volume form $\vol$, take the gravitational action
\begin{equation}
 I_g=\int\vol\left[\frac{\mathcal F R}{2}-\frac{3M^2}{L^2}
 -\frac12\sum_I(\nabla\varphi^I)^2\right] .\label{eq:gravity}
\end{equation}
Use units $\hbar=c=k_B=1$. For $L>0$ choose
\begin{gather}
 f^2=N/1024,\qquad 0<GN/L^2<10^{-6},\nonumber\\
 0<\nu\le0.1,\qquad \lambda=\nu/(2f^2) .\label{eq:parameters}
\end{gather}
On the round three-sphere let $n^A$ be its four unit embedding coordinates, $n^4=\cos\chi$. Conformal time $0<\tau<1.4$ decreases toward the future. The solution, with five complex pairs of real fields, is
\begin{align}
 g&=a^2(-\dd\tau^2+\dd\chi^2+\sin^2\chi\,\dd\Omega_2^2),\nonumber\\
 Z_0&=\frac{f}{a}e^{i\omega_0\tau},\qquad Z_A=\frac{f}{a}e^{i\omega_1\tau}n^A,\nonumber\\
 \omega_0^2&=1+\nu,\qquad \omega_1^2=4+\nu .\label{eq:fields}
\end{align}
Indeed $a^2\lambda r^2=\nu$ shifts both squared conformal frequencies by the same amount. With $T=\arg Z_0/\omega_0$, normalize the four-vector $\operatorname{Re}(Z_A e^{-i\omega_1T})$ to unit length. Its polar angle defines $C$, equal to $\chi$ on this solution. The width of each belt is $0.05a$.

The improved scalar energy density on the unit cylinder is $(5+\nu)f^2$ and the entire potential adds $\nu f^2/2$. With $b=L/a$ the metric equation is
\begin{align}
 (b')^2&=1-b^2+\delta b^4,\quad b(0)=0,\quad b'(0)=1,\nonumber\\
 \delta&=\frac{40\pi G f^2}{3L^2}(1+3\nu/10) .\label{eq:scale}
\end{align}
Appendix~\ref{app:area} bounds the solution by $\sin\tau\le b\le\tau$. In particular $\mathcal F>0$ throughout. In the Einstein metric $\mathcal F g/M^2$ the tensor and all scalar polarizations propagate on the metric null cone. Equation~\eqref{eq:gauss} makes a displacement respond to the local change of $F_j$ at fixed momenta. The constrained forms introduce no faster signal (Supplement Sec.~5).

Since $b\sim\tau$ at zero, a north-pole observer has infinite remaining proper time. A point has time to send a timelike signal to that observer precisely if its spherical distance $\chi$ is less than $\tau$. Thus
\begin{equation}
 \mathcal H:\ \chi=\tau,\qquad \Sigma_-:\ \tau=1,\qquad \Sigma_+:\ \tau=0.30 .\label{eq:cuts}
\end{equation}
The slices are complete Cauchy spheres and the second lies strictly to the future everywhere. The early cap contains the whole first pair; the late cap contains neither pair. The closest approach of either cut to a belt is four belt widths.

\section{Which entropy leaves the cap?}\label{sec:count}

In a charge-free collar of a cut, Gauss' law fixes one shared displacement $m$ per copy. Let $J$ contain the belt indices inside the cap. Changing integer variables from $e$ to $m=e+\sum_{j\in J}q_j$ gives
\begin{equation}
 \mathcal K=\bigoplus_{m\in\mathbb Z}
 \ell^2(\mathbb Z^{|J|})\otimes\ell^2(\mathbb Z^{4-|J|}) .\label{eq:algebra}
\end{equation}
At fixed $m$ the two sides have the full operator algebras of the respective factors. Indeed one can shift each inner charge and compensate with $e$, or shift each outer charge separately (Appendix~\ref{app:phase}). Splitting the connected collar copies the same integer to either side. An Abelian representation has dimension one~\cite{Donnelly}. With normalized Haar measure the only central entropy is the Shannon entropy of $m$.

In Eq.~\eqref{eq:state} every $m$ is exactly zero on both cuts. Early, $J=\{1,2\}$, and tracing over the outer records makes each inner sign maximally mixed. Late, $J$ is empty and the first factor is one dimensional. Writing $\rho_\pm$ for the two observer states gives
\begin{equation}
 \operatorname{Tr}\rho_-^n=2^{N(1-n)},\qquad\operatorname{Tr}\rho_+^n=1 .\label{eq:moments}
\end{equation}
Thus the entropy falls by $N\log2$ with the same matter trace on both slices (Supplement Sec.~6).

The gravitational entropy is the Wald entropy of Eq.~\eqref{eq:gravity}, equal to the Einstein-frame area divided by $4G$:
\begin{equation}
 S_{\rm grav}=\frac{\pi L^2}{G}\frac{\sin^2\tau}{b^2}-\frac{8\pi^2}{3}f^2\sin^2\tau .\label{eq:wald}
\end{equation}
Both terms increase. Their combined gain is less than $[32\pi^2(1+3\nu/10)+8\pi^2/3]f^2$ (Appendix~\ref{app:area}). This yields Eq.~\eqref{eq:result} from the exact geometry and the positive occupation cost.

\paragraph{Splitting the energies.}
The decrease persists when the two signs have different costs. Shift $E_\ell$ in the energy by $(d+\eta_\ell X^2)P$, where $X=\operatorname{Im}(Z_1e^{-i\omega_1 T})/r$, and replace $P^2$ in $U$ by $(1+d^2)P^2$. Take $d=t/8$, $\eta_\ell=t\,3^{-\ell}/100$, $0\le t\le1$. At $X=0$ the excess over empty flux for $x_\ell=y_\ell=s_\ell$ is
\begin{equation}
 \gamma\kappa r^4\left[(1+2d s_\ell)P^2+\sum_j w_j\right].
\end{equation}
Take the equal superposition of strings with $\sum_\ell s_\ell=0$. The terms linear in the signs cancel in each string's total energy. The first variation of $X^2$ vanishes there. The same solution holds throughout this family, while at $t>0$ the relative scalar polarization responds differently to different strings. For even $N\ge1024$, $\Delta S_{\rm out}=-\log\binom N{N/2}$ and $\Delta S_{\rm gen}<-0.34N$ (Supplement Sec.~7).

\clearpage
\section{Vacuum disks on a timelike sheet}\label{sh:overview}

The flux layers miss both cuts. Consider instead a timelike sheet of propagating matter. Light can leave the sheet to reach an observer in the bulk. The boundary of the observer's past can therefore be \emph{spacelike} for the fields carrying the entropy.

In a second scalar-tensor theory the zero set of one gravitational scalar carries $N$ parity pairs of massless two-component complex Dirac fields. For a length \(d>0\) and \(0<c\le 10^{-2}\), put \(\lambda=c/\sqrt{1-c^2}\). The Einstein-frame solution on \(t>-\lambda|z|\) is
\begin{equation}
 g=\left(\frac{(1+c)d}{t+c\sqrt{t^2+z^2}}\right)^2
 (-\mathrm{d}t^2+\mathrm{d}z^2+\mathrm{d}\mathbf y^2).
 \label{sh:mainmetric}
\end{equation}
Time \(t\) decreases to the future. The sheet \(z=0\) has a de Sitter metric. Its conformal vacuum has zero mean stress, while the scalar profile contributes nonnegative null convergence.

An observer at \(z=d,\ \mathbf y=0\) approaches \(t=-\lambda d\) in infinite proper time. The observer's horizon meets the sheet at
\begin{equation}
 t=\sqrt{d^2+|\mathbf y|^2}-\lambda d .
\end{equation}
\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{assets/Figure_2.pdf}
\caption{\textbf{Observer regions on the Dirac sheet.} Common conformal coordinates $\mathbf w$ on the intersection of the horizon and sheet, for $c=10^{-2}$. (a) The early disk has radius $a=0.10$. (b) Three late disks of radius $b_0$, centered $120^\circ$ apart on $|\mathbf w|=a/2$, lie inside the early circle (dashed). The bars show the matched proper perimeters, $P(E_-)=\sum_{j=1}^3 P(E_j)$.}
\label{fig:sheet}
\end{figure}
Its slope is less than one. For two strictly ordered complete Cauchy slices, local evolution within each matter diamond brings the observer regions to this same hyperboloid. In coordinates $\mathbf w=\mathbf y/(\sqrt{d^2+|\mathbf y|^2}+d)$ the proper line element on this section is
\begin{equation}
 \dd l=\frac{2d\,|\dd\mathbf w|}{1-\lambda+(1+\lambda)|\mathbf w|^2} .
\end{equation}
The early disk encloses three disjoint late disks with the same total proper perimeter (Fig.~\ref{fig:sheet}). Both bulk cuts are smooth spheres.

Matching lengths cancels the local term. Each disk contributes $-F_D$ per field~\cite{SheetCHM,SheetKPS}, where $F_D=(\log 2)/4+3\zeta(3)/(8\pi^2)$. The total correlation $\mathcal I\ge0$ of the late disks lowers their union entropy. Set $G=cd^2/N$. The full area estimate (Appendix~\ref{app:sheet}) gives
\begin{align}
 \Delta S_{\rm out}&=-4NF_D-\mathcal I,\quad 0\le\Delta S_{\rm grav}<0.151N,\nonumber\\
 \Delta S_{\rm gen}&<-0.72N .
 \label{sh:mainloss}
\end{align}

A second pair of cuts has three circles on each at equal total length. Two small, distant early disks have vanishing correlations with the rest as they shrink. Two fixed late modes retain a positive correlation. For finite disk sizes and a sufficiently small advance, this increase in total correlation alone exceeds the area gain.

The Dirac fields are intrinsic at every wavelength. Their retarded metric response respects the light cone but develops a growing mode when extrapolated to lengths of order \(\sqrt{NG}\). Supplement Sec.~8 gives the two comparisons and the response calculation.

\section{The role of the horizon algebra}\label{sec:meaning}

The free-field argument for the generalized second law~\cite{SheetWallProof,SheetWallErr} uses localization on null generators and independent translations along them [see the corrected discussion in Ref.~\cite{SheetWallProof}, \href{https://arxiv.org/abs/1105.3445v6}{notes 14 and 17 and Eqs.~(74), (95) and (96)}]. Across a charge-free plateau the same displacement is measured in every angular patch. Gauss' law ties these measurements together. On the timelike sheet the horizon intersection is spacelike for the intrinsic fermions. Neither supplies the independent null-generator algebras used in that argument.

In the first solution the observer loses a complete sign algebra in a fundamental gauge medium. In the second, correlations lower the entropy of the late union of disks. In each case the gravitational gain is smaller than the matter loss. The comparison concerns cosmological horizons in classical scalar-tensor geometries. A law restricted to black-hole event horizons has a different domain. Quantizing gravity would require locating the material and evaluating the entropy on a fluctuating geometry.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820429/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820429}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations.
\end{acknowledgments}

\clearpage
\section*{End Matter}
\appendix
\setcounter{secnumdepth}{1}
\section{Transmission and the observer algebra}\label{app:phase}

In one copy the bulk form $A$, belt forms $B_j^\pm$ and face fields $b_j$ have momenta $E,Q_j^\pm,p_j$, respectively. With Stokes orientations the canonical action is
\begin{multline}
 I_{\rm can}=\int E\,\dd A+\sum_j\int_{\partial W_j}p_j(\dd b_j-B_j^++B_j^-)\\
 +\sum_j\int_{W_j}\big[Q_j^+(\dd B_j^++\dd F_j\wedge A)
 +Q_j^-\dd B_j^-\big] .\label{eq:can}
\end{multline}
Before reduction replace $q_{j\ell}^2$ in Eq.~\eqref{eq:energy} by $[(Q_{j\ell}^+)^2+(Q_{j\ell}^-)^2]/2$. Subtract the integral of this energy density from the canonical action, sum over copies and add Eq.~\eqref{eq:gravity}. This first-order form is regular at $w_j=0$.

Free variation gives $\dd Q_j^\pm=\dd p_j=0$ and $Q_j^+=p_j=-Q_j^-$ on each face. Constancy through the connected interior makes the two face momenta equal. Varying $A$ gives Eq.~\eqref{eq:gauss}. For $V_j=W_j\cap\Sigma$ the periods are
\begin{align}
 \theta&=\int_\Sigma A,\nonumber\\
 \theta_j&=\int_{V_j}(B_j^+-B_j^-)-\int_{\partial V_j} b_j+\int_\Sigma F_j A .\label{eq:period}
\end{align}
The last term follows from $F_j\dd A+\dd F_j\wedge A=\dd(F_j A)$. The corner orientation gives the minus sign. The reduced canonical one-form is $e\,\dd\theta+\sum_jq_j\,\dd\theta_j$, including the motion of the sections.

Joining the oppositely oriented branches at both faces gives $S^2\times S^1$. On each double and on $S^3$ a spatial top form of zero integral is exact. The five periods have range $2\pi$ (Supplement Secs.~2 and 3), giving $L^2((S^1)^5)$ per copy.

In Eq.~\eqref{eq:algebra} the shift $\exp[i(\theta_j-\theta)]$ for $j\in J$ has coefficient $F_j-1$ on $A$, supported inside the cap. For $j\notin J$ the shift $\exp(i\theta_j)$ is supported outside. Together with charge projectors these shifts generate matrix units at fixed $m$. Each side can measure $m$ in the collar, so an operator strictly on one side preserves $m$.

\section{Variation at fixed momenta}\label{app:source}

At fixed momenta the reduced canonical term contributes time endpoints. Thus the source action is $-\int\vol\, V$ with $V$ from Eq.~\eqref{eq:energy}. For example, a variation of $\dd F_j$ in Eq.~\eqref{eq:can} integrates to $-q_j\delta F_j\,\dd A$. At zero bias $\dd A=2\gamma\kappa r^4E\vol$, giving precisely the variation of the electric energy through Eq.~\eqref{eq:gauss}. Kinetic boundary variations cancel by transmission, and the weights vanish smoothly at the moving faces.

In the occupied sector all angular derivatives of the electric and internal costs cancel the derivative of $U$ by Eq.~\eqref{eq:source}. The remaining sources there are
\begin{equation}
 V_{,I}=\lambda r^2\varphi^I,\qquad T^{\rm cost}_{ab}=-\tfrac14\lambda r^4 g_{ab} .
\end{equation}
In the conserved momentum basis every regular history acts on this sector by the phase $\exp[-i\int\vol\,\lambda r^4/4]$. All connected source fluctuations vanish.

\section{Bounding the gain on the two spheres}\label{app:area}

Equation~\eqref{eq:scale} gives $b''+b=2\delta b^3$, so
\begin{equation}
 b(\tau)=\sin\tau+2\delta\int_0^\tau\sin(\tau-s)b(s)^3\,\dd s .
\end{equation}
Up to $\tau=1.4$, $b'\ge\cos\tau>0$ by this formula and $b'\le1$ by Eq.~\eqref{eq:scale} while $b\le1.4$. Continuation gives $\sin\tau\le b\le\tau$. Moreover $(b'\sin\tau-b\cos\tau)'=2\delta b^3\sin\tau>0$, so $\sin\tau/b$ grows to the future. For $\tau\le1$, $b\le1$ gives $b(1)-\sin1\le2\delta(1-\cos1)<\delta$. The first term of Eq.~\eqref{eq:wald} therefore gains at most
\begin{equation}
 \frac{\pi L^2}{G}\left[1-\frac{\sin^2 1}{b(1)^2}\right]
 \le\frac{2\pi L^2\delta}{G\sin1} .
\end{equation}
The right side is less than $32\pi^2(1+3\nu/10)f^2$. The nonminimal term gains less than $8\pi^2 f^2/3$. Inserting Eq.~\eqref{eq:parameters} gives the bound in Eq.~\eqref{eq:result}.

\section{Area of the cuts through the sheet}\label{app:sheet}

In Eq.~\eqref{sh:mainmetric} write a generator as $t=r-\lambda d$, $z=d+rn_z$, $\mathbf y=r\mathbf n_\perp$, with $\mathbf n\in S^2$. Here $r$ is the coordinate distance from the observer. The two graphs $t=q_\pm(\mathbf y)$ of Supplement Eq.~(S63) have slope below $1/2$ and $0<q_--q_+\le4\varepsilon d$, with $\varepsilon=10^{-3}$. Thus the roots $r_\pm=\lambda d+q_\pm(r_\pm\mathbf n_\perp)$ obey $0<r_--r_+\le8\varepsilon d$ and $0.9d<r_\pm<1.22d$.

The angular derivatives of $r$ cancel between the time and radial parts of the null cone metric. Put $x=d/r$, $v=1-\lambda x$. The area per unit solid angle is
\begin{equation}
 \mathcal A=\frac{(1+c)^2d^2}{\mathcal J^2},\qquad
 \mathcal J=v+c\sqrt{v^2+(x+n_z)^2} .
\end{equation}
On this interval $\mathcal J>0.98$ and $-2\lambda\le\partial_x\mathcal J\le0$, since $c\sqrt{1+\lambda^2}=\lambda$. Hence $-6cd<\partial_r\mathcal A\le0$. Integrating over the full sphere, including the rays that miss the disks, bounds the gain of $A_g/(4G)$ by $48\pi\varepsilon cd^2/G$. This also bounds the gain for the smaller advance in the equal-count comparison (Supplement Sec.~8).

\clearpage
\interlinepenalty=10000
\bibliography{assets/References}
\end{document}